\documentclass[11pt]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=23mm,bottom=23mm,headheight=16pt,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{microtype,amsmath,amssymb,amsthm,graphicx,xcolor,hyperref}
\definecolor{ink}{HTML}{242424}
\definecolor{sub}{HTML}{494949}
\hypersetup{colorlinks=true,allcolors=ink,pdftitle={Crossings in random labyrinths},pdfauthor={James Robert Brisbourne and Mack Grenfell}}
\newcommand{\page}[2]{\newpage{\color{ink}\large\bfseries #1\quad #2\par}\smallskip}
\newcommand{\lead}[1]{\textbf{#1.}\enspace}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\conn}{\longleftrightarrow}
\newcommand{\eps}{\varepsilon}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\A}{\mathcal A}

\newcommand{\refitem}[2]{\par\noindent\hangindent=3em\makebox[3em][l]{[#1]}#2}
\begin{document}
\raggedbottom
\thispagestyle{plain}
{\fontsize{24}{27}\selectfont\bfseries Crossings in random labyrinths\par}
{\large\color{ink}Random and adversarial pairing in fused tangles\par}
{\small\color{sub}James Robert Brisbourne and Mack Grenfell\hfill 22 December 2026\par}

At each site of $\ZZ^d$, $d\ge2$, independently join all $2d$ incident half-edges with probability $p$. Otherwise put a perfect matching on them, sampled independently from a common law $\pi$. A path can turn from one edge to another only within a single local block. In two dimensions there are four possible states.
\begin{center}
\includegraphics[width=.96\linewidth]{states.pdf}
\end{center}
We call an all-joined site a \emph{junction}. The two turns can have different probabilities. The straight state lets the paths cross without joining. There is no symmetry assumption on $\pi$, and it may be deterministic.

\lead{Theorem 1} Let $\theta(p)$ be the probability that some edge incident to the origin belongs to an infinite component. For every matching law and $0<p\le1$,
\[
                         \boxed{\quad\theta(p)\ \ge\ 1-\sqrt{1-p}\quad}.
\]
In particular the infimum of the percolating parameters is zero. In dimension two the all-straight law percolates at zero, while the two equiprobable turns without straight paths do not, by the classical bond percolation argument recalled in [2].

\lead{Theorem 2} Fix $p>0$ and $a>0$. Let $M_n$ be the maximum number of edge-disjoint allowed paths across $[0,\lfloor an\rfloor]\times[0,n]^{d-1}$ between its two first-coordinate faces, using only edges of this box. For suitable $c,C>0$ depending on $p,\pi,d,a$,
\[
               \PP_p(M_n<c n^{d-1})\ \le\ C\exp(-c n^{d-1})
\]
for all sufficiently large $n$. In particular, in a square, deleting fewer than $cn$ edges typically leaves a crossing. The paths can share sites.

\lead{Scope} Sections 1--11 concern perfect matchings without reversals [1]. The unfused Lorentz mirror conjecture remains open here. Section 12 proves uniqueness. In Sections 13--17 the law can alternate. We determine the threshold without straight crossings, prove a sharp adversarial threshold even with crossings and give a quantitative obstruction for positive crossing density. Sections 18--20 show that above half fusion, every completion has order $n$ edge-disjoint routes across a square, except on an exponentially unlikely event.

{\small\color{sub}Joint revision. AI-generated mathematics and text, with no human mathematical verification. See the final page for contributions and sources.\par}

\page{1}{Parity and a decision tree}
Write $B_n(x)=x+[-n,n]^d$ on the lattice, $B_n=B_n(0)$ and $S_n$ for the inner vertex boundary. Form a graph by splitting each site into its local blocks and retaining each lattice edge between its assigned blocks. Within a domain keep only the lattice edges with both endpoints there. Paths may revisit a projected site through different blocks. Two sets of sites are connected if the projection of one component meets both. Two connections meeting the same site need not concatenate.

Put $f_n(p)=\PP_p(0\conn S_n)$, where any initial block is allowed, $f_0=1$, and $H_n=\sum_{j=0}^{n-1}f_j$. The event uses only states strictly inside $B_n$, by stopping at first exit to $S_n$. Local finiteness gives $f_n\downarrow\theta$.

\lead{The odd cut [2]} At $p=0$ use the cylinder $\ZZ\times(\ZZ/(2n+1)\ZZ)^{d-1}$. Each component is a cycle or a doubly infinite path. A cycle crosses the cut between layers 0 and 1 evenly. The cut has $(2n+1)^{d-1}$ edges, so at least one belongs to an infinite path. By translation invariance the particular edge from $0$ to $e_1$ has that property with probability at least $(2n+1)^{1-d}$. Up to first contact with $S_n$, the box has the same interior and incident edges as on the lattice. Adding junctions only joins blocks. Thus
\begin{equation}\label{parity}
                       f_n(p)\ge(2n+1)^{1-d}\qquad(n\ge1).
\end{equation}

\lead{Resampling} For any event $F$ preserved by adding junctions, fix all coordinates except $v$. Let $h$ be its indicator at the junction and $b$ its conditional average under a matching. Then $h\ge b$, and its conditional mean is $u=ph+(1-p)b$. Product differentiation and independent resampling give
\[
  \frac{d}{dp}\PP_p(F)=\sum_v\EE_p(h-b),\qquad
  I_v:=\PP_p(F(\omega)\ne F(\omega^{(v)}))=2\EE_p[u(1-u)]
               \le 2(1-p)\EE_p(h-b).
\]
We work with finite events, meaning that only finitely many sites are involved. The last inequality follows separately for $h=0$ and $h=1$.

\lead{Exploration} Choose $k$ uniformly from $0,\ldots,n-1$. Trace all components incident to $S_k$ inside the box, treating the outer boundary as terminal half-edges. Start from every incident edge at the shell, query the state of each visited interior site when first needed, and keep track of its blocks separately. Every successful path meets this shell. This decides $F=\{0\conn S_n\}$. A queried site at radius $r$ has a route back to the shell, possibly of zero length. Its query probability is at most
\[
           \delta_v\le n^{-1}\sum_{k=0}^{n-1} f_{|r-k|}\le 2H_n/n.
\]
For $k=0$ the initial edges merely give the possible starting choices. They are never wired together in any connectivity test.

\page{2}{A quantitative lower bound}
The product decision-tree inequality [3] gives $2\Var_p({\bf1}_F)\le\sum_v\delta_v I_v$ with the resampling convention above. Indeed, run the algorithm on the original input and replace each queried value, in query order, by an independent copy in a second record. Given the past original answers and the algorithm's random choices, the record just before the next replacement has product law. Thus the expected number of changes of the indicator is $\sum_v\delta_v I_v$. Given the final transcript the record still has product law, while the original answer is determined. The probability that the answers differ is $2\Var_p({\bf1}_F)$.

Combining this with the preceding page gives the differential inequality used in decision-tree proofs of sharpness [4],
\begin{equation}\label{diff}
           f'_n(p)\ \ge\ \frac{n f_n(p)(1-f_n(p))}{2(1-p)H_n(p)} .
\end{equation}
Fix $0<p<1$. If $\theta(p)=1$ there is nothing to prove. Otherwise $1-f_n(p)$ is bounded away from zero for large $n$. Integrating the logarithmic derivative of $f_n$ from 0 to $p$, using monotonicity and \eqref{parity}, gives
\[
 (d-1)\log(2n+1)\ \ge\ \log\frac{f_n(p)}{f_n(0)}
        \ \ge\ \frac{pn(1-f_n(p))}{2H_n(p)} .
\]
Consequently $\log H_n(p)/\log n\to1$ at every $p>0$, including when $\theta(p)=1$.

Choose $j_0$ with $f_{j_0}(p)<1$ and put $g_j(t)=-\log(1-f_j(t))$ for $j\ge j_0$, $0\le t\le p$. By \eqref{diff},
\[
 \frac1{\log n}\sum_{j=j_0}^n\frac{g'_j(t)}{j}
 \ \ge\ \frac1{2(1-t)\log n}\sum_{j=j_0}^n\frac{f_j(t)}{H_j(t)}
 \ \ge\ \frac{\log H_{n+1}(t)-\log H_{j_0}(t)}{2(1-t)\log n}.
\]
Integrate over $[0,p]$ and discard the nonnegative initial average after moving it to the right. The averages on the left at $p$ converge to $-\log(1-\theta(p))$ by harmonic averaging. Fatou's lemma on the right yields
\[
            -\log(1-\theta(p))\ge\int_0^p\frac{dt}{2(1-t)}
                             =-\tfrac12\log(1-p).
\]
This proves Theorem 1. The case $p=1$ is immediate. \hfill$\square$

\lead{Walk interpretation} Sample all matchings first. Almost surely every infinite matching path meets infinitely many independent junctions in each direction. Finite cycles avoiding junctions stay finite. Between junctions, a departing ray therefore arrives at another junction or returns to its start in finite time. An infinite component must contain infinitely many junctions, since each has finite degree. A walk choosing a uniform exit at each junction visits infinitely many sites almost surely on such a component. Indeed, every finite set of its junctions has a positive uniform chance of exit within some bounded number of choices. Existence holds almost surely by ergodicity.

\page{3}{Two estimates for increasing events}
For Theorem 2 fix a target $P\in(0,1)$ and a matching law. Parameters used below lie strictly between 0 and $P$ unless indicated. Couple levels by a uniform mark and a matching per site, independently. Increasing means preserved by changing any state to a junction. We follow [6, Sections 5--9], giving the details because different matchings can favour incompatible connections.

\lead{Enlargement} For a finite increasing event $E$, let $E^{+s}$ be the union of its translates by $z\in B_s$. For fixed $0<u<v<1$ there is $\gamma>0$ such that, uniformly in $E$ for large $s$,
\begin{equation}\label{boost}
           \PP_u(E)\ge s^{-\gamma}
              \quad\Longrightarrow\quad \PP_v(E^{+s})\ge1-s^{-\gamma}.
\end{equation}
Here and below radii are rounded down. Write $E_i=E^{+i}$, $a_i(t)=\PP_t(E_i)$. All events in this paragraph are evaluated at $t\in[u,v]$. Let $J_x(E_i)$ be the probability that the indicator varies over the supported states at $x$ when the other states are fixed. If $b_*>0$ is the smallest positive matching mass, the derivative formula gives $a_i'\ge b_*\sum_xJ_x(E_i)$. The product influence theorem [5, Theorem 2.3] bounds that sum below by
\[
         c\,a_i(1-a_i)\log(1/\max_x J_x(E_i)).
\]
All supported atoms have mass uniformly bounded below on $[u,v]$. Hence $|J_x(F)-J_x(G)|\le C\PP_t(F\triangle G)$ by conditioning off $x$.

Set $h=\lfloor\sqrt{s}\rfloor$. For each $t$, all but $O(hs^{1/4})$ indices $h\le i\le s-h$ satisfy $a_{i+h}-a_{i-h}\le s^{-1/4}$ by telescoping. For such $i$ every translate of $E_i$ by $z\in B_h$ lies between $E_{i-h}$ and $E_{i+h}$. Thus its influences differ from those of $E_i$ by at most $Cs^{-1/4}$ at every site. Translating an influence maximiser gives either $\max J_x\le 2Cs^{-1/4}$ or $\sum J_x\ge c h s^{-1/4}$. In either case
\[
               \frac{d}{dt}\log\frac{a_i(t)}{1-a_i(t)}\ge c'\log s .
\]
If the conclusion fails and the premise holds, every log odds is finite throughout the interval. Average over $i$, using nonnegative derivatives for the exceptions, then integrate from $u$ to $v$. The gain is at least $\tfrac12c'(v-u)\log s$, but at most $2\gamma\log s$. Choose $\gamma$ small. In particular, by Theorem 1 applied at a smaller parameter and by taking the limit of finite arm events,
\begin{equation}\label{hole}
                    \PP_v(B_s\not\conn\infty)\le s^{-\gamma}.
\end{equation}
The union here is finite, so taking the decreasing limit commutes with that union.

\page{4}{Changing measure and counting contacts}
\lead{Distance to failure} For a decreasing finite event $D$ let $L_D$ be the fewest site changes needed to reach $D$, using supported states. For $u<v$,
\begin{equation}\label{ham}
         \PP_v(D)\le\exp\{-2(v-u)^2 b_*^2\,\EE_u L_D\}.
\end{equation}
Assume $D$ nonempty. Couple $X$ at level $u$ to $Y$ at level $v$ conditioned on $D$, one site at a time. Write $\nu$ for the conditional law of the next $Y$ given its past and $\mu_t$ for the one-site law at level $t$. If $\nu(s)\le\mu_u(s)$ for every matching $s$, match all its matching mass identically and send the surplus to the junction. This gives $X_i\le Y_i$ in the partial order with junction on top. Otherwise $\|\nu-\mu_v\|_{\rm TV}\ge(v-u)b_*$ and we couple arbitrarily. Always give $X_i$ law $\mu_u$ conditional on the joint past. By Pinsker's inequality each exceptional step costs at least $2(v-u)^2 b_*^2$ in conditional relative entropy. The sum of expected costs is $\log(1/\PP_v(D))$ by the chain rule. Replacing exceptional coordinates in $X$ by their $Y$ values puts it below $Y$, hence in $D$. This proves \eqref{ham}.

\lead{Boundary clusters} Let $\A(r,n;x)$ mean that in $B_n(x)$ two different split-graph components both meet $B_r(x)$ and the outer sphere $S_n(x)$. Omit $x$ at the origin. Call $t$ regular if
\begin{equation}\label{reg}
                  \PP_t(\A(0,n))\le C_t n^{-1/2}\quad(n\ge1).
\end{equation}
Almost every $t$ is regular. To see this count the components meeting $S_m$ inside $B_m$, including isolated boundary blocks. Their number $K$ is at most $2d|S_m|$. Fusion never increases $K$. At a site shared by two such components it reduces $K$ by at least one. Differentiating its mean site by site gives
\[
  -\frac{d}{dt}\EE_t K\ \ge\
     \sum_{x\in B_{\lfloor m/2\rfloor}}
       \PP_t(x\text{ belongs to two components meeting }S_m\text{ in }B_m).
\]
Indeed the drop relative to the present random state is $1-t$ times the drop relative to a fresh matching. Each summand is at least $\PP_t(\A(0,2m))$, by restricting the two paths from $x$ to their first hits of $S_m$. Integration gives $\int_0^1\PP_t(\A(0,2m))\,dt\le C/m$. Markov's inequality and summability on dyadic $m$ give \eqref{reg} there. The event decreases with the outer radius, giving all $n$.

\lead{Simultaneous arms} For fixed $t>0$, let $\rho_t$ be the infimum over $x,y$ of the probability both touch infinite components. This is positive. At large separations it follows by approximating each infinite arm by a finite one and using independence and Theorem 1. For finitely many remaining displacements, forcing junctions along a fixed path joins the sites while preserving an existing arm. This costs at most a fixed positive factor in probability.

\page{5}{From a shared site to a small box}
Define $T_t(r,m)$ to be the minimum, over $x,y\in B_r$, of the probability of an allowed connection between them within $B_m$. For regular $t$ and $1\le r\le m\le n/2$,
\begin{equation}\label{contact}
 \PP_t(\A(r,n))\, T_t(r,m) \ \le\ C_t r^{2d}m^{2d}n^{-1/2}.
\end{equation}
Fix two half-edges at sites $x,y\in B_r$ as candidate starting ports. Explore their full components $U,V$ in $B_n$, querying only sites they visit. Condition on a transcript with distinct components both hitting $S_n$. All unvisited sites still have independent original states. Redraw visited sites independently for a comparison sample, keeping all unvisited sites. This sample has the original product law conditional on the transcript.

With probability at least $T_t(r,m)$ the comparison sample connects $x$ to $y$ in $B_m$. If the projections of $U,V$ already meet in $B_m$, there is a contact there. Otherwise take the portion of that comparison path between its last visit to $U$ before its first visit to $V$ and that visit to $V$, using projected sites. All internal sites retain their states. Making just the first endpoint a junction in the original configuration attaches this segment to $U$. It cannot merge $U$ with $V$, since no block there belonged to $V$. Thus there is now a contact with $V$ at the other endpoint. This also works for a single edge.

Consequently a successful comparison implies, in the original configuration, a contact in $B_m$ either already or after forcing one specified site there, taking a union over the possible sites. Forcing any fixed site costs at most $1/t$ in probability. A contact at $z\in B_m$ between two boundary clusters implies $\A(0,\lfloor n/2\rfloor;z)$. Summing over both endpoints of the segment and the initial ports proves \eqref{contact}. No positive association is used.

\lead{Iteration} For each regular $t$ there is $\chi\in(0,1)$ such that for all large $n$
\begin{equation}\label{zone}
     \PP_t(\A(\exp((\log n)^\chi),n))\le n^{-1/4}.
\end{equation}
Indeed if $\PP_t(\A(r,n))\le n^{-1/4}$, put $R=\lfloor r^{1+\eta}\rfloor\le n/4$ for small fixed $\eta<\min(\gamma,1/4)$ from \eqref{hole}. Then $T_t(R,2n)\ge\rho_t/2$ for large $r$. Join two sites of $B_R$ by $O(r^\eta)$ lattice waypoints spaced at most $r/3$ apart. Use the infinite arms from the endpoints on the event that both exist. Also require an infinite arm from some site within $r/4$ of each intermediate waypoint. Consecutive arms start within $B_r$ of the earlier waypoint. Unless $\A(r,n)$ occurs there, their initial segments to its outer sphere are connected in its box. The total error is $O(r^\eta(r^{-\gamma}+n^{-1/4}))$, proving the bound.

\page{6}{Joining a short chain of connections}
To finish \eqref{zone}, choose $D=100d$ and large fixed $r_0$. Start at $n_0$ sufficiently large for \eqref{contact} with $r=m=r_0$ to give the initial estimate. The minimum there is positive by forcing junctions. Iterate $r_{i+1}=\lfloor r_i^{1+\eta}\rfloor$, $n_{i+1}=n_i^D$. Apply \eqref{contact} at $(r_{i+1},2n_i,n_{i+1})$ and the preceding bound to obtain
\[
        \PP_t(\A(r_{i+1},n_{i+1}))\le C_t n_i^{4d}n_{i+1}^{-1/2}
                                     \le n_{i+1}^{-1/4}.
\]
The estimates are uniform in the starting $n_0$ above the fixed minimum. For arbitrary large integer $n$, iterate backwards by taking the integer part of the $D$th root until the next root is below that minimum, then run forwards using these intermediate integers. Each next size lies between $n_i^D$ and $(n_i+1)^D$, so the bounds still hold. As $\log r_i$ grows by a factor at least $1+\eta/2$, any $0<\chi<\log(1+\eta/2)/\log D$ works.

\lead{Chain estimate} Fix $0<u<v<1$ with $v$ regular, and $K>0$. Suppose $x_0,\ldots,x_\ell$ are in $B_{n/2}$ with $\ell\le(\log n)^K$. Suppose each consecutive pair connects at level $u$ in $B_{3n/4}$ with probability at least $(\log n)^{-K}$. Then at level $v$ the endpoints connect within $B_n$ with probability at least $\rho_v-o(1)$, uniformly. More precisely, except on an event of probability $o(1)$, a component connects a small box at each end. We detail the form used later.

Use $\chi$ from \eqref{zone} for $v$ and set
\[
   b=\lfloor\exp((\log n)^{\chi/2})\rfloor,\qquad
   s=\lfloor\exp((\log n)^{\chi^2/4})\rfloor.
\]
Both dominate every fixed power of $\log n$. For each waypoint require an infinite arm from $B_s(x_i)$, using \eqref{hole}. Exclude at every waypoint the events $\A(s,b;x_i)$ and $\A(5b,\lfloor n/5\rfloor;x_i)$ using \eqref{zone}. For each step longer than $3b$ in sup norm, \eqref{boost} gives a connection in $B_{3n/4+s}$ between the two $s$-boxes with failure probability at most $s^{-\gamma}$, with $\gamma$ for $(u,v)$. All errors summed are $o(1)$.

Use one fixed arm per waypoint for both adjoining links. Each long connection exits both $b$-boxes, so joins the two chosen arms there. For a shorter step both arms start in the first $5b$-box and join inside its $n/5$-box. The same tests attach infinite arms from the exact endpoints whenever both exist. In fact the argument only uses the chosen arms up to distance $\lfloor n/4\rfloor$ from their own centres. Indeed $\lfloor n/4\rfloor-3b>\lfloor n/5\rfloor$ for large $n$. They can be replaced by any such finite arms. All joining paths lie in $B_n$.

\page{7}{A scale at which connections become unlikely}
Choose fixed levels $0<u<t<v<w<z<P$, with $t,v,z$ regular. Let $0<\lambda<\rho_t/2$. Our goal is an unbounded sequence of $n$ with
\begin{equation}\label{goal}
           T_w(\lfloor n/(\log n)^4\rfloor,n)\ge c_0>0.
\end{equation}
If the same bound holds at $t$ with $\lambda$ for infinitely many $n$, we are done. Otherwise, for every sufficiently large $n$ define
\[
     k(n)=\min\{r\ge1:T_t(r,n)<\lambda\}\le n/(\log n)^4 .
\]
By \eqref{zone}, two infinite arms starting in its inner box are connected in $B_n$ except with probability at most $n^{-1/4}$. Thus $k(n)$ dominates every fixed power of $\log n$.

\lead{Many separate trials} Put $k=k(n)$ and select $x,y\in B_k$ witnessing the failure. Make a deterministic graph on $B_k$, joining two sites if their level-$u$ connection probability in $B_{\lfloor n/2\rfloor}$ is at least $(\log n)^{-10}$. This includes nearest neighbours by the single edge between them. By the chain estimate with $K=10$ at levels $u,t$, the graph distance from $x$ to $y$ exceeds $(\log n)^{10}$. Take $J=\lceil(\log n)^3\rceil$ alternating sites along a shortest path. No two of these sites are adjacent in the deterministic graph, so their pairwise connection probabilities are less than $(\log n)^{-10}$.

At level $u$ the expected number of these sites reaching $S_{\lfloor n/2\rfloor}$ is at least $J\theta(u)$. Choose one reaching component for each successful site. Deducting the expected number of connected pairs gives at least $J\theta(u)-J^2(\log n)^{-10}$ distinct components in expectation. To destroy all these arms, one must change a site of every such component, and one site touches at most $2d$ components. Apply \eqref{ham} to absence of a connection from $B_k$ to that sphere. We obtain
\begin{equation}\label{dense}
    \PP_v(B_k\not\conn S_{\lfloor n/2\rfloor})\le \exp(-c(\log n)^3).
\end{equation}

\lead{A smaller box for joining nearby sites} Put $m=\lfloor n/(\log n)^4\rfloor$. Infinitely often
\[
                  4 k(n)\le(\log n)^6\big(k(m)-1\big).
\]
Indeed, otherwise $k(n)/n$ would eventually be at least twice $k(m)/m$. Iterating down to a fixed finite range of large integers contradicts $k(n)/n\le1$. Along those scales $T_t(k(m)-1,m)\ge\lambda$. Between any two sites of $B_{4k}$ take a chain in that box with steps at most $k(m)-1$, using $O((\log n)^6)$ steps. Each link has probability at least $\lambda$ in the translate of $B_m$ about its initial site. Since $k\le m$, the chain estimate with ambient radius $12m$ at levels $t,v$ gives
\begin{equation}\label{join}
                             T_v(4k,12m)\ge\rho_v/2 .
\end{equation}

\page{8}{Merging boundary clusters in successive shells}
Work on the scales just chosen, and set $R=\lfloor n/4\rfloor$. In $B_R$ explore at level $v$ all components meeting $S_R$. Query only the sites of those components. With probability $1-o(1)$ their projections come within $k$ of every point of $B_{2\lfloor n/16\rfloor}$. Indeed a translated arm in \eqref{dense} must hit $S_R$ before reaching the translated outer sphere. Use a union bound over $O(n^d)$ points. This density condition is determined by the exploration.

Condition on such a transcript. Unvisited sites have independent original states. Each queried matching is promoted independently to a junction with probability $(w-v)/(1-v)$. No additional randomness is needed at a site already joined. We use disjoint shells to add some level-$w$ connections, keeping the full original explored components throughout.

Put $l=\lfloor n/16\rfloor$. Partition radii from $2l$ down to $l$ into $L=\lceil(2d+2)\log_2 n\rceil$ layers of nearly equal integer thickness. Track groups of the original boundary components joined by the connections used so far. At radius $s$ count just groups with an original member reaching $B_s$. At the start there are at most $2d|S_R|$ groups. Consider the layer from $s$ to $r<s$. If at least two groups reach $B_r$, fix one such group $G$.

On each sphere $S_j$, $r+13m<j<s-13m$, both $G$ and the other counted groups have representatives, since original members run to $S_R$. There are projected sites of the two classes within $4k$ of a common centre on $S_j$. Indeed the sphere is nearest-neighbour connected for $d\ge2$. Label each site there by a group within $k$ using density, prescribing the two representatives first. All such groups are counted at $s$. An adjacent change of class gives the claim, as does a shared representative.

\lead{One trial} In the $12m$-box at this centre, sample fresh level-$v$ states at queried sites and retain unqueried states there at level $v$. This comparison is independent of earlier layers and has product law. By \eqref{join}, with probability at least $\rho_v/2$ a path joins the selected sites. Along it, take a segment from $G$ to another group with no queried interior site, or a shared site. All visited projections in this box are counted at $s$. The segment exists by taking consecutive queried visits with different classes. Its interior remains usable at level $w$. Actual junctions at the two endpoints suffice, with conditional probability at least $((w-v)/(1-v))^2$. A shared site needs only one junction. The fresh comparison states are independent of these promotions.

Use radii spaced $26m$ apart. Freeze all groups, representatives and trial boxes at the start of the layer. Share the actual site states across trials, use independent auxiliary redraws, and record all successful mergers simultaneously at the end. Only independence within a fixed group's trials is needed. Conditional on the transcript and past layers, the trials for this fixed group use disjoint boxes and have independent randomness. Thus the probability it fails to merge is at most $\exp(-c n/(Lm))$. The same bound applies to each group reaching $B_r$. A union bound over groups and layers costs $O(L n^d)$, which still gives $o(1)$.

\page{9}{From local connections to many crossings}
After a successful layer, every group reaching the inner radius has merged with another counted group, unless at most one reaches that radius. Thus the new count is at most the maximum of one and half the previous count. In the nontrivial case each surviving group contains at least two previously counted groups, and those sets of constituents are disjoint. Only original members determine reach, so no new group enters the count. After $L$ layers all level-$v$ boundary components meeting $B_l$ are joined in $B_R$ at level $w$ with probability $1-o(1)$. Two sites in $B_l$ simultaneously have infinite level-$v$ arms with probability at least $\rho_v$. Restrict them to $B_R$. Hence $T_w(l,n)\ge\rho_v-o(1)$, proving \eqref{goal} on an unbounded sequence.

\lead{Good sites on a coarse grid} Fix a large $n$ from \eqref{goal} and set $N=4n$, $h=N/4$. In the first two coordinate directions use grid spacing $h$. In each $B_N(x)$ centred at a grid site $x$, mark $x$ and its four grid neighbours. Use the radii $s,b$ of the chain estimate at level $z$ with ambient radius $N$. At each mark $y$ require an arm from $B_s(y)$ to $S_h(y)$ within $B_h(y)$. Select one such path by a common deterministic rule depending only on that box. Call $x$ good if these five paths exist and are all joined in $B_N(x)$ at level $z$.

By \eqref{hole} the five arms exist with high probability. Connect the central mark to each neighbour by a chain with steps at most $\lfloor n/(\log n)^4\rfloor$. Each step then has probability at least $c_0$ within $B_{3N/4}(x)$ at level $w$. There are $O((\log N)^4)$ steps. The finite-arm conclusion of the chain estimate at levels $w,z$ shows the probability a site is bad is $o(1)$. The rule selects the identical split-graph path at a shared mark for every certificate using it, so adjacent good sites share a path. Good indicators are independent for collections with disjoint boxes.

\lead{Robust planar crossing} Freeze a scale with bad probability $\eps$ sufficiently small. In a grid rectangle of comparable side lengths of order $q$, absence of a nearest-neighbour good left-right crossing implies a top-bottom path of bad sites using also diagonal steps. This deterministic square-grid duality follows by tracing the boundary of the good sites reachable from a virtual left column, taking the sites immediately on its far side. Loop-erase this path. Except with probability $Ce^{-cq}$ every such simple top-bottom grid path, before any deletions, has at least half its sites good. Indeed a path of $j$ sites has at most $2^j$ possible choices of a bad subset. From $j/2$ bad sites one can greedily pick at least $j/C_d$ with disjoint boxes, since $N/h=4$. Sum $O(q)8^j2^j\eps^{j/C_d}$ over $j\ge c q$.

\page{10}{Disjoint paths and the order of the bound}
Write $m'$ for the growing side length in Theorem 2, keeping the good scale $N$ fixed. In a plane parallel to the first two axes choose the leftmost grid column at first coordinate $-2N$ and the rightmost at least $2N$ beyond $\lfloor am'\rfloor$, with excess less than one spacing. Use all rows of a translate of the grid with second coordinate in $[2N,m'-2N]$. This is a fixed-aspect grid rectangle with $q$ of order $m'/N$.

Each removed lattice edge can spoil at most a bounded number of good grid sites by invalidating their entire $N$-boxes. On the high-probability event of the preceding page, even after spoiling fewer than $c q$ sites a good left-right chain survives. Otherwise the dual path would have had fewer than half its sites good originally, after choosing $c$ small enough. The overlapping certificates give an allowed path from outside the left face to outside the right face. Trim from its last visit to the left face before first hitting the right face. It lies in the required rectangle in the first two coordinates and stays within $N$ of the plane in the other coordinates. This trimming uses the original local blocks at the faces and requires no boundary wiring.

In dimension two this proves that the edge cut between the faces has size at least $c q$ except with probability $Ce^{-cq}$. The edge form of Menger's theorem on the split graph gives the required edge-disjoint paths. The level-$z$ paths survive at $P$.

In dimension $d>2$ choose parallel planes with remaining coordinates spaced $2N+1$ apart, each at least $N$ from the boundary. This gives $J\asymp(m'/N)^{d-2}$ disjoint slabs with independent certificates. The probability that at least half fail is at most
\[
                   2^J(Ce^{-c q})^{J/2}\le C'e^{-c' (m')^{d-1}}.
\]
Otherwise the successful slabs together carry at least $c qJ/2$ edge-disjoint paths. Absorb the fixed scale into the constants. At $P=1$ use the straight coordinate lines. This proves Theorem 2. \hfill$\square$

\lead{What is sharp} The number of edges in a transverse cut is $(m'+1)^{d-1}$, so the power in the path count is optimal. For some laws the failure exponent is also optimal along a subsequence. Assume $P<1$ and give positive weight to both of the following matchings. In directions 1 and 2 pair the two horizontal half-edges with the two vertical ones in either turning pattern. Pair all remaining directions straight. Along one interior column in direction 2, use alternating turns so the incoming left edges at heights $0,1$ are paired through their common vertical edge, likewise $2,3$ and so on. Do this at every remaining transverse coordinate. When $m'$ is odd all left edges at the column are accounted for in these disjoint returns. No crossing is possible. This event costs at most $C(m'+1)^{d-1}$ in negative log probability. Thus even absence of a single crossing can have probability at least $\exp(-C(m'+1)^{d-1})$.

\page{11}{Conductance and earlier results}
\lead{Corollary} Give every edge of the split box unit conductance and wire the two opposite faces separately. With the probability bound of Theorem 2 the effective conductance lies between $c n^{d-2}$ and $C n^{d-2}$. In particular, for fixed aspect ratio in two dimensions it stays bounded away from zero with high probability.

Indeed, send equal fractions of a unit current along the $M_n$ edge-disjoint paths, erasing any cycles. Its energy is at most $|E_{\rm box}|/M_n^2\le C n^{2-d}$ on the stated event. The minimum energy of a unit flow is the effective resistance. Conversely a voltage dropping linearly in coordinate 1 from one face to the other has energy at most $C n^{d-2}$ and bounds conductance above. This concerns the full split network in the box. A limit theorem for the motion of a walker would need additional arguments.

\lead{Comparison} In dimension two [1, Theorem 4] treats high junction density, the case without straight crossings, and sufficiently low density of turns. Its paragraph after the theorem asks about positive junction density. Theorem 1 covers the entire mixture of the three pairings. The full definition of a scatterer in [1] also allows immediate reversals. If all other sites reverse every ray, motion between junctions reduces to nearest-neighbour site percolation. For $p<1/(2d-1)$ a union bound over simple paths rules out an infinite component in that example.

Bezuidenhout and Grimmett [7, Sections 2 and 4] prove a limit theorem under additional assumptions and use many crossings of auxiliary block systems. Shtengel and Chayes [8, Section II] give the same independent local connectivity model as switches with complete cross-links at loop weight one. Thus the model itself has precedent. The candidate contributions here are the uniform bound, the full range of matching laws and the quantitative box theorem.

\small
\refitem{1}{G. Grimmett, M. Menshikov and S. Volkov. \href{https://www.statslab.cam.ac.uk/~grg1000/papers/USmprf.pdf}{Random walks in random labyrinths}. \emph{Markov Processes and Related Fields} 2 (1996), 69--86.}
\refitem{2}{G. Kozma and V. Sidoravicius. \href{https://arxiv.org/abs/1311.7437}{Lower bound for the escape probability in the Lorentz mirror model on the lattice}. arXiv:1311.7437.}
\refitem{3}{R. O'Donnell, M. Saks, O. Schramm and R. Servedio. \href{https://arxiv.org/abs/cs/0508071}{Every decision tree has an influential variable}. arXiv:cs/0508071.}
\refitem{4}{H. Duminil-Copin, A. Raoufi and V. Tassion. \href{https://arxiv.org/abs/1705.03104}{Sharp phase transition for the random-cluster and Potts models via decision trees}. arXiv:1705.03104, Section 3.}
\refitem{5}{G. Grimmett, S. Janson and J. Norris. \href{https://arxiv.org/abs/1207.1780}{Influence in product spaces}. arXiv:1207.1780.}
\refitem{6}{D. Contreras, S. Martineau and V. Tassion. \href{https://arxiv.org/abs/2107.06326}{Supercritical percolation on graphs of polynomial growth}. arXiv:2107.06326v3.}
\refitem{7}{C. Bezuidenhout and G. Grimmett. \href{https://www.statslab.cam.ac.uk/~grg1000/papers/USbg6.pdf}{A central limit theorem for random walks in random labyrinths}. \emph{Ann. Inst. H. Poincaré Probab. Statist.} 35 (1999), 631--683.}
\refitem{8}{K. Shtengel and L. Chayes. \href{https://arxiv.org/abs/cond-mat/0402615}{Vertex models and random labyrinths. Phase diagrams for ice-type vertex models}. arXiv:cond-mat/0402615.}

\normalsize
\page{12}{Uniqueness and the effect of dead ends}
\lead{Theorem 3 (uniqueness)} In the model of Theorem 1 there is almost surely exactly one infinite component for every $p>0$. The same uniqueness conclusion, whenever there is percolation, holds for independent matching laws periodic under a full-rank group of translations, with the same positive junction probability.

\lead{Proof} Bezuidenhout and Grimmett [7, Theorem 3.1] already proved uniqueness for the homogeneous model. We include the periodic extension by the method of Burton and Keane [9]. Translation ergodicity makes the number of infinite components constant almost surely. Forcing every site in a connected box to be a junction merges all components meeting it. This modification has positive probability on any positive-probability event, since the outside projections have positive probability and the box is independent. It only adds connections. If the number were finite and at least two, some fixed box would meet all of them with positive probability, a contradiction.

If there were infinitely many, some box would meet at least three with positive probability. After forcing the box to junctions, the merged component has at least three infinite branches upon deletion of the box. Indeed an infinite simple ray in each original component has a tail outside, and the outside connections have not changed. Call such an all-junction box an encounter.

Take disjoint translates of this box on a spaced period grid inside a much larger cube of side $L$. Truncate at the cube boundary leaving a separate leaf on each outgoing edge. Contract each encounter to a vertex, retaining the split graph elsewhere. Deleting an encounter vertex leaves at least three distinct components in its former component reaching boundary leaves. Contractions elsewhere cannot join them, since each other box contracted is connected without using the deleted box. Take a spanning tree in each component with leaves on the boundary and prune down to the minimal subtree joining its boundary leaves. Each encounter has degree at least three there, since the paths joining those three sets of leaves must pass through it. The forest has at most $O(L^{d-1})$ such vertices. The expected number of encounters is of order $L^d$, a contradiction. Existence in the common-law case follows from Theorem 1.\hfill$\square$

\lead{Cuts} Suppose instead that independently each site is a junction with probability $p$, separates all ends with probability $\eps$, and otherwise pairs them. If $(2d-2)p<\eps$, every component is finite and the diameter at a fixed edge has an exponential tail. Trace simple paths in the split graph from either orientation of the edge. Stop branches that revisit a used block. At a previously visited site there is at most one continuation since a junction has only one block. Between fresh sites stop on a repeated block, so this deterministic part terminates. Conditional on the path history, the expected number of continuations at a fresh departure is at most
$1-\eps-p+(2d-1)p<1$.
Linearity over path histories bounds the expected number surviving $k$ fresh departures by twice this number to power $k$. Reaching distance $k+2$ needs at least $k$ fresh departures. This proves the estimate, and a countable union gives finiteness.

\page{13}{The alternating planar model}
The same local pictures can produce a different threshold if the turns alternate. Draw the square lattice and its dual. At each corner $(v,f)$, with $v$ incident to face $f$, draw one strand between the midpoints of the two bordering edges at $v$. These strands are edges of the medial square lattice. At a primal edge $uv$ separating faces $f,g$, join its four incident strands according to this table.
\begin{center}
\begin{tabular}{cll}
State & Pairs or junction & Probability \\ \hline
$A$ & $(u,f)(u,g)$ and $(v,f)(v,g)$ & $a$\\
$B$ & $(u,f)(v,f)$ and $(u,g)(v,g)$ & $b$\\
$X$ & $(u,f)(v,g)$ and $(u,g)(v,f)$ & $x$\\
$J$ & all four together & $q$
\end{tabular}
\end{center}
Choices are independent with $a+b+x+q=1$. Call a component of strands a shape. State $X$ lets strands cross without joining. The turns $A,B$ exchange their geometric roles on the two sublattices of midpoints. If $a=b$ the law is homogeneous and Theorems 1 and 3 apply with $p=q$. Theorem 3 gives uniqueness whenever $q>0$ and an infinite shape exists, even if $a\ne b$.

\lead{Projection} Each shape projects to a connected set of primal vertices using only bonds outside $A$, and to a connected set of dual vertices using only bonds outside $B$. Indeed, a step changing the primal endpoint cannot be in $A$, and similarly for the face. Each vertex or face has just four corners. Hence if $\max(a,b)\ge1/2$, almost surely every shape is finite, including at equality, by critical finiteness for square-lattice bond percolation [10,11].

\lead{Face parity lemma} In any assignment, suppose $v$ has an infinite primal path using $B,J$ and $f$ has an infinite dual path using $A,J$. Then the shape of $(v,f)$ is infinite.

Suppose the shape were finite. In the unsplit medial grid its strands form a finite even edge set, including when both pairs at an $X$ are used. Decompose it into edge-disjoint simple cycles. Label each medial face by the parity of the number of these cycles surrounding its interior. Labels vanish outside a bounded set and flip across exactly the strands in the shape.

The faces of the medial grid correspond to primal vertices and dual vertices. Across a $B$ bond the two primal labels agree. To compare them, pass across the two strands adjacent to one of the dual faces. As these strands are paired, there are either zero or two flips. An $A$ bond gives the dual equality and a junction gives both. Each assumed infinite path therefore has constant label zero. But the labels at $v,f$ must differ across the chosen strand.\hfill$\square$

\page{14}{Thresholds with and without an adversary}
\lead{Theorem 4} For independent states an infinite shape exists almost surely if
\[
                         \max(a,b)+x<1/2.
\]
When $x=0$ this is necessary and sufficient, equivalently $q>|a-b|$.

Indeed the primal $B,J$ bonds have density $1-a-x$, and the dual $A,J$ bonds have density $1-b-x$. Each field separately is independent bond percolation above the critical value $1/2$ [10,11]. Both have infinite clusters almost surely. Some fixed box meets both with positive probability. Since $q>0$, we may force every edge in a slightly enlarged box to be a junction at positive probability, preserving both paths and connecting them to the two faces at a prescribed corner. The face parity lemma and ergodicity now give existence. This argument needs no independence between the primal and dual fields. The projection obstruction proves necessity for $x=0$.

In particular an interior point of the percolating interval at $x=0$ remains percolating under a sufficiently small perturbation of the three probabilities $a,b,x$. If $x=0$ and $a,b<1/2$, the probability that a fixed corner has a finite shape of diameter at least $n$ is at most $Ce^{-cn}$. Indeed both projections have diameter at least $n-O(1)$ in common Euclidean coordinates, and the projection fields now coincide with those in the face parity lemma. At least one of the two root clusters must be finite. A finite cluster of this diameter has a surrounding circuit of dual closed bonds of at least this diameter up to a fixed error, by tracing its outer edge boundary. Such bonds have density below $1/2$. A circuit crossing a fixed ray from the root at distance $k$ has diameter at least $k-O(1)$ as well. Summing the subcritical diameter tail [12] at the possible intersections gives the bound.

\lead{Theorem 5} Declare each bond a junction independently with probability $q$. After seeing the entire junction set an adversary may assign any of $A,B,X$ elsewhere. For $q>1/2$, almost surely some corner belongs to an infinite shape simultaneously for every assignment. For $q\le1/2$ there is a choice for which every shape is finite almost surely.

For the first assertion use just the $J$ bonds in both lattices. The two infinite-arm events at a given corner are increasing in the same independent field, each with positive probability. Positive association [10] gives a positive probability of both, by taking limits of finite arm events. Ergodicity yields such a corner almost surely. The face parity lemma protects it even against the use of $X$. In the other direction, choose $A$ everywhere off the junctions. Then a shape projects into a primal junction cluster, almost surely finite.\hfill$\square$

\page{15}{Counting the shapes}
\lead{Theorem 6} Suppose $x=0$. Write $\kappa(t)=\EE[1/|C_t(0)|]$ for the mean cluster count per vertex in independent square-lattice bond percolation at density $t$, counting an infinite cluster with reciprocal zero. The limiting expected number of shapes per primal edge is
\[
                 \frac{\kappa(a)+\kappa(b)}{2}-q .
\]
In this formula turns are counted separately through $\kappa$. A junction contributes the linear correction.

\lead{Finite identity} Take a planar square grid with $n$ by $n$ vertices, and its plane dual with one exterior vertex. Use its plane medial graph on the sphere, including the strands around the outer face. Let $s$ count shapes, $j$ count junctions, $k_B$ count components of primal $B$ bonds, and $k_A^*$ count components of dual $A$ bonds, including isolated vertices. Then
\[
                      s=k_B+k_A^*-j-1 .
\]
To see this, smooth the paired vertices and retain one degree-two mark on any vertexless loop. The drawing has $E-V=j$ by the degree sum. The complementary regions initially correspond to the primal and dual vertices of the unsmoothed medial picture. Smoothing $B$ opens a passage exactly between the opposite primal regions, smoothing $A$ exactly between the opposite dual regions. A junction opens neither. Thus the final face count is $k_B+k_A^*$. Euler's formula $V-E+F=1+s$ gives the identity.

\lead{Limit} In a free finite box the sum of reciprocal cluster sizes is exactly the cluster count. Compare it with the sum of the reciprocal infinite-lattice sizes over box vertices, using the same interior bonds. Only clusters touching the boundary can be affected. Their number in the box is at most the number of boundary vertices, and each contributes an error at most one. The same estimate holds on the dual after removing the exterior vertex and its incident bonds, which changes the count by $O(n)$. There are $n^2$ primal vertices, $(n-1)^2+1$ dual vertices and $2n(n-1)$ primal edges. Take expectations in the finite identity and divide by $2n(n-1)$. Altering the way the boundary strands are closed changes the answer by $O(n)$ before division, since replacing any one local connection changes the component count by a bounded amount.\hfill$\square$

\lead{At zero fusion} For any fixed common matching law the probability $\theta(p)$ in Theorem 1 is right-continuous at zero. It is increasing and is the infimum of the continuous finite escape probabilities. Thus all zero-fusion trajectories are finite almost surely exactly when $\theta(p)\to0$ as $p\downarrow0$, by countability and translation invariance.

\page{16}{Sharpness for a fixed mixture}
Fix $\alpha+\beta+\xi=1$ with nonnegative entries and take $(a,b,x)=(1-q)(\alpha,\beta,\xi)$. Couple by adding junctions. Let $q_c$ be the infimum of parameters with percolation. Theorem 5 gives $q_c\le1/2$. Above $q_c$ an infinite shape exists and is unique almost surely. Below $q_c$ a given shape has an exponential diameter tail. This last assertion needs proof because the pairing law can depend on the sublattice.

Write $f_n^i$ for the escape probability to radius $n$ in the medial grid at a site of type $i=0,1$, $F_n=f_n^0+f_n^1$, $S_n=\sum_{k<n}F_k$, $F_0=2$. The exploration in Section 1 still decides either escape event. Its query probability at each site is at most $2S_n/n$, by bounding either local escape probability by their sum. The resampling estimate there applies at each site separately. Adding the inequalities of Section 2 gives, for $0<q<1$,
\[
          F_n'\ge \frac{n F_n(1-\max_i f_n^i)}{2(1-q)S_n}.
\]
Fix $0<u<v<q_c$. For all large $n$ the last numerator factor is at least $1/2$ uniformly on $[0,v]$. Thus $F_n'/n\ge F_n/(4S_n)\ge\frac14\log(S_{n+1}/S_n)$. Sum from a fixed large index through $N$ and integrate from $u$ to $v$. The left side is at most $\sum_{n\le N}F_n(v)/n=o(\log N)$. The right side is at least $(v-u)\log S_{N+1}(u)/4-O(1)$. Hence $S_n(u)=n^{o(1)}$.

Given $0\le q<q_c$, choose $q<t<u<v<q_c$. Integrate the logarithmic derivative from $t$ to $u$ to get $F_n(t)\le 2\exp[-(u-t)n/(4S_n(u))]$. These bounds are summable. Integrate again from $q$ to $t$, now with uniformly bounded $S_n(t)$, to get exponential decay. Finite-volume continuity handles zero, and an arm from a fixed corner to at least half the diameter gives the assertion.

Conversely, exponential decay at zero implies $q_c>0$. Tile the medial grid by even-sided $L$-boxes. Mark one if any site inside reaches distance $L$ using the surrounding three-by-three boxes. At zero its probability is $O(L^2e^{-cL})$, so by continuity it is below $8^{-10}$ for a fixed large $L$ and all small $q$. An infinite path yields arbitrarily long simple neighbouring paths of marked boxes from some box. Among $m$ distinct boxes at least $m/9$ have both coordinates equal modulo three, hence disjoint determining sets. A union bound over at most $8^m$ such paths rules this out. Thus $q_c=0$ when $\alpha=\beta$ by Theorem 1, and $q_c=|\alpha-\beta|/(1+|\alpha-\beta|)$ when $\xi=0$ by Theorem 4.

\page{17}{A six-edge change for alternating tangles}
\begingroup
\normalsize
\clubpenalty=10000
\widowpenalty=10000
\lead{Theorem 7 (Brisbourne)} Independently on each edge of $\ZZ^2$ choose one of $A,B,X,J$ with respective probabilities $a,b,x,q\ge0$, where $a+b+x+q=1$. In the alternating tangle of Section 13, if
\[
        x>0\qquad\text{and}\qquad
        \max(a,b)\ge \tfrac12-2^{-70}x^4,
\]
then almost surely every shape is finite. This includes equality and allows $q=0$.

The bound, the comparison by terminal partitions and the fifteen configurations are Brisbourne's \hyperlink{diamond-D1}{[D1, Theorem 11 and Figure 3]}. We reduce his eight specified edges to six and describe the configurations by walks that can be checked by hand.

\lead{Corners and projection} A corner $(z,f)$ joins the midpoints of the two edges at vertex $z$ bordering face $f$. At an edge $yz$ with adjacent faces $f,g$, four corners meet. State $A$ pairs corners having the same vertex, $B$ pairs those having the same face, $X$ pairs those differing in both entries, and the junction $J$ joins all four. A shape is a connected component of corners.

Swapping vertices and faces exchanges $A,B$ and fixes $X,J$, so assume $a\ge b$. Call a primal bond open unless it is in state $A$. Each step within a shape either fixes the vertex or follows an open bond. Since a vertex has just four corners, an infinite shape forces an infinite open cluster. Bonds are open independently with probability $p=1-a$. If $p\le1/2$, thresholding the same independent uniform marks at $p$ and $1/2$ embeds them in fair bonds, whose clusters are finite as proved below. It remains to treat
\[
                  0<p-\tfrac12\le 2^{-70}x^4.
\]

\lead{One square} Take $u=(4,-1)$, $v=(5,-1)$, $w=(4,0)$ and $w'=(5,0)$. Require $X$ on all four sides and $A$ on the two edges from $w'$ to the north and east. Leave both exterior edges at $w$ free. To \emph{fire}, change $uv,uw$ to $A$, deleting these two open bonds.

\noindent\begin{minipage}[c]{.28\linewidth}
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(110,100)(-3,-2)
\linethickness{1pt}
\put(20,16){\line(1,0){48}}
\put(20,64){\line(1,0){48}}
\put(20,16){\line(0,1){48}}
\put(68,16){\line(0,1){48}}
\linethickness{.7pt}
\multiput(68,65)(0,6){5}{\line(0,1){3}}
\multiput(69,64)(6,0){5}{\line(1,0){3}}
\multiput(20,16)(48,0){2}{\circle*{3.6}}
\multiput(20,64)(48,0){2}{\circle*{3.6}}
\put(68,94){\circle*{3}}
\put(98,64){\circle*{3}}
\put(15,11){\makebox(0,0)[tr]{$u$}}
\put(73,11){\makebox(0,0)[tl]{$v$}}
\put(15,69){\makebox(0,0)[br]{$w$}}
\put(63,69){\makebox(0,0)[br]{$w'$}}
\small\color{sub}
\put(44,40){\makebox(0,0){$m$}}
\put(44,4){\makebox(0,0){$B$}}
\put(44,82){\makebox(0,0){$T$}}
\put(5,40){\makebox(0,0){$L$}}
\put(86,40){\makebox(0,0){$R$}}
\put(86,82){\makebox(0,0){$G$}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.69\linewidth}
Solid edges carry $X$ before firing and dashed edges carry $A$. Write $z_f$ for $(z,f)$, with faces labelled as drawn. In particular $B$ in a subscript denotes the bottom face. The two $A$ edges pair the two corners at each of their far ends in both states of the square. At $w'$ they give the passage $w'_R,w'_G,w'_T$. Tracing the remaining three pairs gives the following lists in order of traversal.
\end{minipage}
\[
\begin{array}{c@{\qquad\qquad}c}
 \text{Before firing} & \text{After firing} \\ \hline
 u_B\;v_m\;w'_R\;w'_G\;w'_T\;w_m\;u_L & u_B\;u_m\;u_L \\
 v_B\;u_m\;w_L & v_B\;v_m\;w'_R\;w'_G\;w'_T\;w_m\;w_L \\
 v_R\;w'_m\;w_T & v_R\;w'_m\;w_T
\end{array}
\]
This exhausts the boundary. All four edges at $w'$ are specified, while the two specified sides at each of $u,v,w$ expose two corners there. Including the four at the far ends gives ten, paired identically before and after firing regardless of the other states.

\lead{Diamonds} Use coordinates $(r,d)=(s+t,s-t)$ for $(s,t)\in\ZZ^2$. Lattice points are exactly the integer pairs of equal parity. Each unit cell of the $(r,d)$ grid contains one bond, the diagonal with endpoints of equal coordinate parity. Cut the grid along multiples of eight in both coordinates. Each closed square of side eight gives a diamond of $64$ bonds, one per cell. The interiors are disjoint, and the only shared vertices are the \emph{terminals} on the cuts. There are $4^2+3^2=25$ interior vertices and $4(5-1)=16$ terminals per diamond, counting each corner once.

Locate the six-edge change in the diamond $0\le r,d\le8$. Use its translates by $(8i,8j)$ in $(r,d)$ coordinates for all $i,j\in\ZZ$. All six edges have both endpoints strictly inside, including the far ends $(5,1),(6,0)$ in the original coordinates. Different copies share no corner because the two bonds incident to a corner have a common vertex.

Call a corner internal if both its incident bonds belong to one fired copy. An infinite shape must have infinitely many noninternal corners. Otherwise the shape could meet only finitely many copies, since access is through an exposed corner and each copy is finite. Any finite path between noninternal corners can be rerouted through each fired copy by the displayed pairs. Thus simultaneous firing preserves an infinite shape whenever one exists. By projection the remaining open set, denoted by $\eta$, must then have an infinite cluster.

\lead{The firing law} The \emph{pattern} in an open set requires the four sides open and the two other edges at $w'$ closed. Given all open indicators, closed edges are $A$ and the open edges are independently $X$ with probability $x/p$, since $p=b+x+q$. When the six states occur, fire with independent probability $p^4$. Given the indicators, the patterns thus fire independently with probability
\[
                         (x/p)^4 p^4=x^4.
\]
No other configuration of indicators can fire. This gives a description of $\eta$ using only independent density-$p$ bonds and one independent coin of bias $x^4$ per diamond.

\lead{Fifteen terminal splits} The partition of the terminals records connections by open bonds within one diamond, including isolated terminals. Write $ij$ for the vertex $(i,j-4)$ in the original coordinates. In particular $u,v,w,w'$ read $43,53,44,54$. List the terminals clockwise from the left tip. Between $t_j$ and $t_{j+1}$ put their common interior neighbour $h_j$, for $1\le j\le15$.
\[
\begin{array}{c|*{16}{c}}
 j   &1&2&3&4&5&6&7&8&9&10&11&12&13&14&15&16\\ \hline
 t_j &04&15&26&37&48&57&66&75&84&73&62&51&40&31&22&13\\
 h_j &14&25&36&47&47&56&65&74&74&63&52&41&41&32&23&{}
\end{array}
\]
Let $\pi_i$ have singleton blocks $t_1,\ldots,t_i$ and one remaining block $\{t_{i+1},\ldots,t_{16}\}$ for $0\le i\le15$. For step $k$ we want the deletion of $uv,uw$ to take $\pi_{k-1}$ to $\pi_k$. Join the terminals after $t_k$ by a walk $S_k$. Start at $t_{k+1}$ and append $h_j,t_{j+1}$ for each $j=k+1,\ldots,15$ in order. Thus $S_{15}$ is just $t_{16}$. Repeated edges count once. Attach $w$ to this walk by $R_k$, and $u$ to $t_k$ by $P_k$. The tables give successive vertices, including the starting vertex. Membership in a walk refers to its vertices.
\[
\begin{array}{r|l|l}
 k & R_k & \text{last vertex} \\ \hline
 1\text{--}9   &44\;54\;53\;63 & h_{10} \\
 10            &44\;54\;53\;52 & h_{11} \\
 11\text{--}14 &44\;54\;53\;63\;64\;65\;55\;45\;35\;25\;24\;23 & h_{15} \\
 15            &44\;54\;53\;63\;64\;65\;55\;45\;35\;25\;24\;14\;13 & t_{16}
\end{array}
\]
For example, $S_9$ starts $73,63,62$, so $R_9$ joins it at $63$. The path $P_9$ ends $74,84$. Although $74$ occurs twice as $h_8=h_9$, neither occurrence belongs to $S_9$. The last column below includes both indices.
\[
\begin{array}{r|l|l}
 k & P_k & \{j:h_j\in P_k\} \\ \hline
 1  &43\;33\;34\;24\;14\;04 &1\\
 2  &43\;33\;34\;35\;25\;15 &2\\
 3  &43\;33\;34\;35\;36\;26 &3\\
 4  &43\;33\;34\;35\;36\;37 &3\\
 5  &43\;33\;34\;35\;36\;46\;47\;48 &3,4,5\\
 6  &43\;33\;34\;35\;36\;46\;47\;57 &3,4,5\\
 7  &43\;33\;34\;35\;36\;46\;56\;66 &3,6\\
 8  &43\;33\;34\;35\;45\;55\;65\;75 &7\\
 9  &43\;33\;34\;35\;45\;55\;65\;64\;74\;84 &7,8,9\\
 10 &43\;33\;34\;35\;45\;55\;65\;64\;63\;73 &7,10\\
 11 &43\;42\;52\;62 &11\\
 12 &43\;42\;52\;51 &11\\
 13 &43\;42\;41\;40 &12,13\\
 14 &43\;42\;41\;31 &12,13\\
 15 &43\;42\;32\;22 &14
\end{array}
\]

Open precisely the edges of $P_k,R_k,S_k$ together with $uv,uw$, as in \hyperlink{diamond-D1}{[D1, Figure~3]}. The vertices satisfy $|i-4|+|j-4|\le4$, the diamond condition, and each step changes one digit by one. All four square sides occur, since $R_k$ begins $44,54,53$. The only neighbours used at $54$ are $44,53$, so the two required exterior bonds are closed.

The last vertex of $R_k$ belongs to $S_k$, and $R_k$ contains no terminal except its endpoint when $k=15$. The only terminal of $P_k$ is $t_k$. The last column for $P_k$ has no index greater than $k$, so $P_k$ misses $S_k$ even at the repeated neighbours of the tips. It also misses $R_k$. The first nine rows avoid $44,54,53,63$, and row 10 avoids $44,54,53,52$. For $k\ge11$ all vertices of $P_k$ apart from $43$ have second digit at most two, whereas $R_k$ avoids $43$ and stays at second digit at least three.

Hence deletion leaves $t_k$ separate from the later terminals, all joined to one another. Earlier terminals are isolated. Restoring $uv,uw$ joins the two pieces since $u\in P_k$ and $v,w\in R_k$. The partitions are therefore $\pi_{k-1}$ before and $\pi_k$ after deletion.

\lead{Comparison in a diamond} Finer partitions are smaller. An upper set is closed under merging blocks. Let $\mu$ be the partition law for fair bonds and $\nu_r$ the law for independent density-$r$ bonds followed by deletion of $uv,uw$ on the pattern with probability $x^4$. Thus $\eta$ gives $\nu_p$, and $\nu_{1/2}$ uses the same coin even if $x>1/2$.

For the empty and full sets the comparison is trivial. Take any nonempty proper upper set $U$. It contains the coarsest partition $\pi_0$ and excludes the finest $\pi_{15}$. Taking the first index $k$ with $\pi_k\notin U$ gives $\pi_{k-1}\in U$. Deleting edges can only refine a partition, so it cannot bring a configuration into $U$. At density $1/2$ the exact set just constructed has probability $2^{-64}$ and leaves $U$ on heads. Consequently
\[
                    \nu_{1/2}(U)\le\mu(U)-2^{-64}x^4 .
\]
Use the same $64$ independent uniform marks for the two starting densities, opening below the respective thresholds, and the same independent coin. Outputs can differ only if some mark lies between $1/2$ and $p$, an event of probability at most $64(p-1/2)$ by the union bound. This argument requires no monotonicity of the firing rule. Hence
\[
 \nu_p(U)\le \nu_{1/2}(U)+64(p-\tfrac12)
 \le \mu(U)-2^{-64}x^4+64\cdot 2^{-70}x^4=\mu(U).
\]

\lead{From terminals to the lattice} Fix a terminal $t$ and an integer $n\ge1$. In the first $m$ diamonds of an enumeration, consider the event that $t$ connects to a terminal outside $[-n,n]^2$. Paths split at shared terminals and the pieces concatenate there, so the partitions determine the event. With all other partitions fixed it is an upper set in each coordinate. Independence lets us replace $\nu_p$ by $\mu$ one diamond at a time without decreasing its probability.

As $m\to\infty$ the events increase to the full-lattice connection event, since every connecting path can be taken finite. Letting $n\to\infty$ bounds the probability that $t$ reaches infinitely many terminals in $\eta$ by the corresponding probability for fair bonds. This is zero by the fact proved next. A cluster with finitely many terminals is finite. Removing them leaves finitely many pieces by bounded degree, each confined to one diamond. Take a countable union over $t$ and apply the projection after firing.

\lead{Why fair bonds have only finite clusters} We give the argument for Harris's theorem \hyperlink{diamond-D3}{[10]}, using the counting argument of Burton and Keane \hyperlink{diamond-D4}{[9]} and Zhang's planar argument as in \hyperlink{diamond-D5}{[12]}. Declare a dual bond open exactly when the primal bond it crosses is closed. Each field separately consists of independent fair bonds.

The number of infinite primal clusters is almost surely constant. Indeed, approximate any translation-invariant event $E$ in probability by events $E_j$ on finitely many bonds. Each $E_j$ has a distant independent translate also approximating $E$. Their intersection then approximates $E$, giving $\PP(E)=\lim_j\PP(E_j)^2=\PP(E)^2$. Prescribing finitely many bonds on an event of positive probability gives a set of outcomes of positive probability, since the projection onto the other coordinates has positive measure and every prescription has positive probability independently of them.

If this constant were finite and greater than one, some square would meet all infinite clusters with positive probability. Opening all internal bonds merges them and joins only finitely many other clusters, contradicting constancy.

If there were infinitely many, some fixed square would meet three distinct infinite clusters with positive probability. Open all its internal bonds. We now have, with positive probability, a connected square whose removal from its cluster leaves at least three infinite components. Indeed each of the three old clusters has an infinite tail outside the square, and no exterior bond was changed. Call such a square an encounter.

Take disjoint translates strictly inside $[-N,N]^2$ on a grid of fixed integer spacing, with $N$ a large integer. Contract each encounter in the open graph restricted to the large square. Deleting its contracted vertex separates at least three branches reaching the large boundary, by following the three tails up to first contact with that boundary. Contracting other connected squares cannot reconnect the branches. In each component meeting the boundary take a spanning tree and prune to the minimal subtree joining its boundary vertices. Every encounter still has degree at least three, one edge towards each separated branch. All leaves lie on the boundary. A tree with at least two vertices has $2+\sum_{\deg v\ge3}(\deg v-2)$ leaves by summing degrees. Thus the number of encounters is at most $8N$, whereas its expectation grows as a positive constant times $N^2$ by translation invariance. Thus there is at most one infinite cluster. The dual field has the same law up to translation.

Suppose the primal field percolates with positive probability. Then both fields percolate almost surely. In each field the graph induced by the vertices outside a fixed square has at most one infinite cluster almost surely. Otherwise closing all bonds incident to vertices inside would contradict uniqueness.

For the square $[-n-1/4,n+1/4]^2$ with integer $n\ge1$, say a side has an arm if an open bond exits through that side from inside and continues along an infinite simple path outside. In either field the probability of no arms tends to zero. Indeed the square eventually meets an infinite cluster, and a simple ray from inside has a last exit. Such rays exist by repeatedly choosing a continuation admitting arbitrarily long simple paths, using finite degree.

By rotation the four probabilities of missing a side in a given field are equal, say to $z_n$. The four absence events are decreasing in that field, so
\[
                    z_n^4\le \PP(\text{no side has an arm})\longrightarrow0.
\]
For completeness, two decreasing indicators on finitely many independent fair bits have nonnegative covariance. Condition on the last bit and induct on the others. The covariance of the conditional means is one quarter of the product of their changes, hence nonnegative. Iterate for intersections, then take limits from arms reaching finite distances, using finite degree again.

By a union bound, for large $n$ there is positive probability of primal arms east and west and dual arms north and south. Exterior uniqueness in each field joins the two corresponding exit points by a simple arc outside the square, except for its endpoints. The sides avoid lattice vertices of both kinds and no exit is at a corner. The closed exterior with infinity added is a disk, so two arcs joining alternating boundary points must meet by the Jordan curve theorem. A primal and a dual open arc cannot meet, by the definition of dual openness. This contradiction proves the fair-bond assertion. \hfill$\square$

\lead{Range and precedent} For every $0<x\le1/2$, put
\[
              a=\tfrac12-2^{-71}x^4,\qquad b=q=(1-a-x)/2 .
\]
Since $0<2^{-71}x^4<x/2$ and $x\le1/2$, we have $1/4<a<1/2$ and $0<b=q<1/4$. The theorem applies. This gives examples with arbitrarily small $x>0$, both turn probabilities below $1/2$, positive junction probability and almost surely only finite shapes.

When $b=q=0$ the model is Manhattan pinball with turn probability $a$. Indeed, send a midpoint $(s,t)$ to $(i,j)=(s+t-1/2,s-t-1/2)$. Orient even rows east and odd rows west, even columns south and odd columns north. At even $i+j$ the $A$ pairs are south with west and north with east, and at odd $i+j$ they are south with east and north with west. Each joins an incoming edge to an outgoing one and makes the unique allowed turn. State $X$ goes straight. Li \hyperlink{diamond-D2}{[D2]} proved finiteness for $a>1/2-\eps$ for some $\eps>0$ in this special case. The proof here uses no pinball estimate.

\endgroup
\page{18}{Connections forced by the fused set}
\label{sec:forced}
Fix a set $J$ of fused bonds in the square lattice. A completion assigns
$A,B$ or $X$ to every remaining bond. A corner $(v,f)$ joins a primal
vertex to an incident face centre in the radial graph. Each primal bond
$uv$ and its dual $fg$ give a diamond with sides $(u,f),(v,f),(v,g),(u,g)$.
A rectangular patch consists of a rectangle of whole diamonds in radial
grid coordinates. We retain all boundary sides as ports but make no
connections outside the patch. The plane is also allowed.

Two corners are \emph{forced together} if they belong to the same
shape in every completion. The path witnessing this may depend on the
completion. Write $J^*$ for the dual bonds corresponding to $J$.
In a patch both bond graphs use only the diamonds in that patch, with
isolated vertices retained.

\medskip\noindent
\textbf{Proposition (two extremal completions).}
For any two corners in the patch or plane,
\[
 (v,f)\text{ and }(w,g)\text{ are forced together}
 \ \Longleftrightarrow\ 
 v\longleftrightarrow w\text{ in }J
 \text{ and }f\longleftrightarrow g\text{ in }J^* .
\]
Thus it suffices to test the all-$A$ and all-$B$ completions.

\begin{proof}
With every free bond in state $A$, a strand can change its primal
vertex only at a fusion. The all-$B$ completion gives the dual
necessity.

Fix any completion and colour each radial edge by the indicator of
membership in the shape containing $(v,f)$. Around each diamond
the four bits sum to zero in $\mathbb F_2$, since each local block has
even size. Every finite cycle is a mod-two sum of diamond boundaries.
Integrating the bits from a base point therefore gives a potential $h$
on radial vertices, with colour
\[
                        c(u,z)=h(u)+h(z).
\]
At a fusion all four colours agree, so $h$ agrees across both diagonals.
The two connections on the right imply $h(v)=h(w)$ and $h(f)=h(g)$.
Thus $c(w,g)=c(v,f)=1$.
\end{proof}

\medskip\noindent
\textbf{Corollary (the common infinite class).}
Let $J$ be independent bond percolation of parameter $q>1/2$. Write $C$
and $C^*$ for the respective infinite clusters of $J$ and $J^*$, and
$\theta_{\rm b}(q)$ for the usual bond percolation probability. Almost
surely the corners belonging to an infinite shape in every completion
form exactly one infinite class of the forced relation, namely
\[
           \mathcal K=\{(v,f):v\in C,\ f\in C^*\}.
\]
Its density is at least $\theta_{\rm b}(q)^2$. For $q\le1/2$ the
all-$A$ completion has only finite shapes almost surely.

\begin{proof}
Existence and uniqueness of the two bond clusters follow separately
from Harris--Kesten [10,11] and Burton--Keane [9]. Both membership events for a
fixed corner are increasing in the same bond variables, so Harris's
inequality gives the lower bound. Translation ergodicity gives the
density, applied to each corner orientation. The proposition forces all
these corners together. If either endpoint lies in a finite cluster, the
corresponding constant completion traps the corner over finitely many
vertices. The same argument at and below criticality uses the absence of
an infinite primal cluster.
\end{proof}

\page{19}{Many crossings against every completion}

Here $q$ is the junction probability of Section 13. Use physical coordinates $(x,y)=(u+v-1/2,u-v-1/2)$ for a bond midpoint
with primal coordinates $(u,v)$. The midpoints form $\mathbb Z^2$.
A physical edge joins consecutive midpoints around a corner. Within
$[0,n]^2$ keep only physical edges with both endpoints in the box,
splitting each midpoint into its local blocks. Let $M_n(\omega)$ be
the maximum number of edge-disjoint left--right paths. Sharing a
midpoint is permitted.

\medskip\noindent
\textbf{Theorem 8 (robust adversarial crossings).}
For every $q>1/2$ there are $c,C>0$ such that
\[
 \mathbb P_q\left(\min_{\omega\ {\rm completing}\ J} M_n(\omega)
                 <cn\right)\le C e^{-cn}.
\]
For $q\le1/2$ the same minimum divided by $n$ tends to zero in
probability. Above $1/2$, with the stated high probability the unit
conductance network wired at the two faces has effective conductance
bounded below by a positive constant simultaneously for all completions.

\begin{proof}
Fix a large integer $L$. For $(i,j)\in\mathbb Z^2$ centre a block at
$L(i+j,i-j)$ in primal coordinates. A block is good if it has all four
crossings below, using $J$ on the primal lattice and $J^*$ on the
dual. Coordinates in the table are relative to the centre. Move each
dual endpoint inward by $1/2$.
\[
\begin{array}{c|c|c|c}
 &\text{direction}&\text{horizontal interval}&\text{vertical interval}\\ \hline
 \text{primal}&\text{left--right}&[-2L,2L]&[-L,L]\\
 \text{primal}&\text{top--bottom}&[-L,L]&[-3L,3L]\\
 \text{dual}&\text{top--bottom}&[-L,L]&[-2L,2L]\\
 \text{dual}&\text{left--right}&[-3L,3L]&[-L,L]
\end{array}
\]
By planar duality a missing crossing entails a closed dual crossing in the other direction, up to the outer boundary bonds. Subcritical exponential decay [12] and a union bound over starting points give bad
probability $\varepsilon_L\to0$. No independence between the two
lattices is used.

Choose these crossings with fixed tie breaking. The first and third
must meet transversely, giving a distinguished fusion in the block.
Neighbouring coarse centres differ by $(\pm L,\pm L)$ in primal
coordinates. The second crossing meets the first crossing of its own
block and of each good neighbour, since it spans the vertical range
of each and its horizontal range lies inside each. The fourth crossing
likewise meets the third crossing of its own block and of each good
neighbour. Thus the distinguished fusions of adjacent good blocks are
connected on both bond graphs.

The physical square of radius $12L$ about $(2Li,2Lj)$ contains the
diamonds of these paths for the block and its neighbours. Apply the
proposition in that whole patch. The distinguished fusions are joined
inside it in every completion. The boundary ports do not introduce any
outside connections.

Use coarse columns $-3$ through $\lceil n/(2L)\rceil+3$. Take rows $7$
through $\lfloor n/(2L)\rfloor-7$. For large $n$ the number of rows
$m$ is comparable to $n/L$. All patches stay between heights $0$ and
$n$, and distinguished fusions in the extreme columns lie strictly
beyond the respective vertical sides of the target.

\page{20}{Surviving edge deletions}
With probability at least $1-Ce^{-cm}$ every simple top--bottom coarse
path using also diagonal steps contains at least $m/2$ good blocks.
Indeed, a violating path on $k\ge m$ vertices has at least $k/2$ bad
blocks. For a prescribed such subset one residue pair modulo $14$
contains at least $k/(2\cdot14^2)$ of its members with disjoint
patches. Sum the bounds
\[
             C m\,8^k\,2^k\,\varepsilon_L^{\,k/(2\cdot14^2)}
\]
over $k\ge m$, taking $L$ large and then fixed.

Delete any set of physical edges and discard blocks whose patch
contains either endpoint of any deleted edge. Each deletion discards
at most $D=2\cdot13^2$ blocks. If fewer than $m/(2D)$ edges are
deleted, a nearest-neighbour left--right chain of intact good blocks
survives by square-grid site crossing duality. Apply the local result
only in intact patches. Concatenate the routes through the distinguished
fusions, and trim from the last visit to $x=0$ before the first hit
of $x=n$ to that hit. Interior completions may be extended arbitrarily
outside the box. This proves the cut bound simultaneously for every
completion. Edge Menger in each split graph gives the path count.
Sending equal fractions of a unit flow down simple edge-disjoint paths
costs at most $2n(n+1)/M_n^2$ in energy, giving the conductance claim.

For $q\le1/2$ choose the all-$A$ completion. Each crossing uses a first
horizontal edge from $x=0$ to $x=1$ whose primal vertex belongs to a
$J$-cluster of sup-radius at least $(n-1)/2$, by comparison with the
final horizontal edge into $x=n$. These first edges are distinct for
edge-disjoint paths. The expected number of qualifying edges is $o(n)$
by absence of infinite critical clusters. Apply Markov's inequality.
\end{proof}

\medskip\noindent
\textbf{Application to the alternating law.}
For independent diamond states with probabilities $a,b,x,q$ the same
linear crossing and conductance bounds hold if
$\max(a,b)+x<1/2$. Use primal bonds in $B$ or $J$ and dual bonds
in $A$ or $J$. Their respective densities are $1-a-x$ and $1-b-x$.
Simultaneous openness forces a fusion, and the potential is constant
across a primal $B$ diagonal and across a dual $A$ diagonal. This is
exactly the sufficient direction of the local argument. Independence
of disjoint patches is unchanged. The converse for the forced relation
uses free choices on all unfused bonds and is not asserted for this law.

\lead{What was verified} The accompanying Lean file \texttt{Universal.lean} verifies the potential identities on a grid, parity for local pairings and an abstract equivalence for colour tests. Interpreting the tests as connectivity and passing to the plane are written arguments. The program \texttt{enumerate.cpp} compares all completions on a three-by-three patch with the two extremal tests, including boundary ports. This finite calculation is independent of the proof.

\page{21}{Sources and contributions}
\lead{First edition} Sections 1--11 and the quantitative estimates of Theorems 1 and 2 come from Mack Grenfell's \href{https://hexagonmath.org/abs/2612.06074v1}{first edition} of this paper. James Robert Brisbourne independently obtained percolation for every positive junction density by a related parity and decision-tree argument in \hyperlink{diamond-D1}{[D1]}. We give the quantitative version once.

\lead{Joint edition} Brisbourne's draft and subsequent research update [D1] give the alternating model, the counting and sharpness arguments, the two-colouring criterion, the adversarial threshold allowing straight crossings and the comparison behind Section 17. We give a common treatment, including the six-edge reduction. Sections 18--20 develop the colouring argument into a test for forced connections and a quantitative crossing bound simultaneous over all completions. No simulation is used to infer percolation.

\lead{Method and checks} Brisbourne's draft reports substantial use of Claude (Anthropic). Grenfell directed the first edition using OpenAI Codex. Codex generated the mathematics and text of the first edition, prepared the joint revision and its additional arguments, and wrote the verification code. No human mathematical verification, peer review or priority is claimed. The accompanying \href{https://github.com/macklpgr/random-labyrinths/releases/tag/v3}{repository} includes finite tests and partial Lean checks of parity and potentials. The probabilistic and geometric arguments are written proofs.

{\small James Robert Brisbourne \quad\href{https://orcid.org/0009-0002-7816-3865}{0009-0002-7816-3865}\\
Mack Grenfell \quad\href{https://orcid.org/0009-0009-6690-5121}{0009-0009-6690-5121}\par}
\smallskip
\lead{Further references} References [1]--[8] follow Section 11.
\small
\refitem{D1}{\hypertarget{diamond-D1}{J. Brisbourne.} \emph{Random tangles with fused crossings}. Unpublished draft, December 2026, Theorem 11, Section 5 and Figure 3. See also the author's research update of 22 December 2026, Section 1.}
\refitem{D2}{\hypertarget{diamond-D2}{L. Li.} \href{https://arxiv.org/abs/2006.10797}{On the Manhattan pinball problem}. arXiv:2006.10797v2.}
\refitem{9}{\hypertarget{diamond-D4}{R. M. Burton and M. Keane.} Density and uniqueness in percolation. \emph{Comm. Math. Phys.} 121 (1989), 501--505.}
\refitem{10}{\hypertarget{diamond-D3}{T. E. Harris.} A lower bound for the critical probability in a certain percolation process. \emph{Proc. Cambridge Philos. Soc.} 56 (1960), 13--20.}
\refitem{11}{H. Kesten. The critical probability of bond percolation on the square lattice equals $1/2$. \emph{Comm. Math. Phys.} 74 (1980), 41--59.}
\refitem{12}{\hypertarget{diamond-D5}{G. Grimmett.} \emph{Percolation}. Second edition. Springer, 1999.}
\par

\end{document}